\documentclass[11pt,a4paper,twoside]{article}
\usepackage[hmargin=23mm,top=23mm,bottom=20.5mm,headheight=15pt,headsep=15pt,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage{microtype,fancyhdr,titlesec}
\usepackage[font=small,labelfont=sc,skip=6pt,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Xiaoyu Li},pdftitle={The Information Cost of Order in Gradient Descent},
 pdfsubject={Window counts, Silver stepsizes and arithmetic tensor geometry},bookmarksnumbered=true}
\titleformat{\section}[block]{\centering\normalfont\large\bfseries}{\thesection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 3pt}{9pt plus 1pt minus 2pt}
\titleformat{\subsection}[runin]{\normalfont\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{.62em}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{8pt plus 2pt minus 4pt}%
 \setlength{\belowdisplayskip}{8pt plus 2pt minus 4pt}%
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\newcommand{\para}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\Prob}{\mathbb P}
\newcommand{\expt}{\mathbb E}
\newcommand{\loss}{\mathcal L}
\newcommand{\Deck}{\mathcal D}
\newcommand{\vy}{\nu_2}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Id}{\mathsf I}
\newcommand{\fibre}{\mathcal A}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\cost}{\mathsf C}
\newcommand{\HH}{\mathsf H}
\newcommand{\hbin}{\mathrm h_2}
\newcommand{\dbin}{\mathrm d_2}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\one}{\mathbf 1}
\definecolor{ink}{RGB}{32,65,100}
\definecolor{rust}{RGB}{156,64,33}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{17.5}{22}\selectfont\mdseries The Information Cost of Order in Gradient Descent\par}
\vspace{8pt}
{\large Xiaoyu Li\par}
\vspace{2pt}
{\small University of New South Wales\par}
{\small\href{mailto:xiaoyu.li2@unsw.edu.au}{\texttt{xiaoyu.li2@unsw.edu.au}}\par}
\endgroup
\smallskip
\renewenvironment{abstract}{\begin{list}{}{\leftmargin=1.8em\rightmargin=1.8em}\item\relax
\small\noindent\textsc{Abstract.}\enspace}{\end{list}}
\begin{abstract}
How much of a gradient descent schedule is lost when we retain only the
counts of all contiguous windows of length at most $b$? For the Silver
schedule of length $n=2^K-1$, the binary logarithm of the worst-case
error ratio over compatible orders is asymptotic to
$\tfrac12\log_2(1+\sqrt2)$ times the number of bits needed to recover
the order; both scale as $\Theta(n/b)$ whenever $b=o(n)$. Even the
expected error under a uniform compatible order grows as $2^{\Theta(n/b)}$
on a single one-dimensional smooth convex function chosen before the draw,
and verifying a constant-factor error bound from positioned windows
requires $\Theta(n/b)$ queries. In dimension at least two, the expected
and $q$th-moment error exponents are given exactly by the Legendre dual
of a binary mutual-information rate function, while a single
two-dimensional instance produces super-polynomial blowup with
probability tending to one. In arithmetic tensor geometry, jointly
recovering a uniform permutation of the Silver steps from its $b$-window
counts at relative price $\ell$ per correction bit has exact cost
governed by the exponential moments of the missing information and
robust cost governed by its mean. Near $b=\tfrac12\log_2 n$, a Gaussian
transition separates the two costs.
\end{abstract}

\section{Introduction}
Without momentum or auxiliary memory, accelerated gradient descent stores
its state entirely in the temporal order of its step sizes~\cite{AP}.
On a convex quadratic, permuting those steps leaves the last iterate
unchanged because the update matrices $I-h_i\nabla^2 f$ commute; step
order enters only through intermediate numerical stability~\cite{AGZ}.
On a general smooth convex function, noncommutativity is severe:
permuting the step multiset preserves every step-distribution invariant
of~\cite{L2}, yet placing two long steps next to each other spoils
convergence~\cite[Section~6]{L2}. If we forbid all short-range collisions
by prescribing the exact counts of every contiguous window up to length
$b$, how much of the global order remains undetermined, and how badly
can the final error degrade?

For a list $h=(h_1,\ldots,h_n)$ of nonnegative steps and an instance
$\xi=(f,x_\star,x_0)$, set
\begin{equation}\label{gd}
 x_i=x_{i-1}-h_i\nabla f(x_{i-1}),\qquad
 \loss(h;\xi)=\frac{2(f(x_n)-f(x_\star))}{\norm{x_0-x_\star}^2},
 \qquad \E(h)=\sup_\xi\loss(h;\xi).
\end{equation}
The supremum ranges over differentiable convex functions with $1$-Lipschitz
gradient on finite-dimensional Euclidean spaces, minimizers $x_\star$
and starting points $x_0\ne x_\star$. For $1\le b\le n$ the \emph{deck}
$\Deck_b(h)$ records, for every word $u$ of length $1\le k\le b$,
\[
 N_h(u)=\#\{1\le i\le n-k+1:(h_i,\ldots,h_{i+k-1})=u\}.
\]
Overlaps count, but starting positions are lost. Equality of decks is
$b$-abelian equivalence~\cite{KSZ}. Throughout, $\log$ denotes the
binary logarithm and $\ln$ the natural logarithm.

\subsection{The reference schedule}
Let $\rho=1+\sqrt2$, $p=\log\rho=1.27155\ldots$ and let $\vy(i)$ be the
largest $j$ with $2^j\mid i$. The Silver schedule of Altschuler and
Parrilo~\cite{AP} of length $n=2^K-1$ is
\begin{equation}\label{silver}
 H_K=(1+\rho^{\vy(i)-1})_{i=1}^n,
 \qquad H_0=(),\qquad H_{k+1}=(H_k,1+\rho^{k-1},H_k).
\end{equation}
Its first two nonempty lists are $(\sqrt2)$ and $(\sqrt2,2,\sqrt2)$.
The \emph{scale} of a list is one plus its sum. For $H_K$ the scale
and worst error are
\begin{equation}\label{silverrate}
 W=\rho^K=(n+1)^p,\qquad \E(H_K)=(2W-1)^{-1}.
\end{equation}
Thus the error decays as $n^{-p}$. Appendix~\ref{app:cert} proves the
block certificate we use for~\eqref{silverrate}.

\subsection{Order and final error}
Fix $K\ge1$. Define the Silver fibre, its missing information in bits and
the uniform law on it by
\[
 \fibre_b=\{h:\Deck_b(h)=\Deck_b(H_K)\},\qquad
 I_b=\log|\fibre_b|,\qquad U_b=\operatorname{Unif}(\fibre_b).
\]
At $b=1$ the deck records only the one-letter histogram, so $\fibre_1$
is the set $\X_K$ of all distinct permutations of $H_K$. Identifying an
order in $\fibre_b$ takes $\lceil I_b\rceil$ bits with a fixed-length
code. For $N\ge1$ we compare the worst-case ratio on $\fibre_b$ with the
expected ratio on $\R^N$ when the instance is chosen before the draw,
\begin{equation}\label{ratios}
 R_b=\max_{h\in\fibre_b}\frac{\E(h)}{\E(H_K)},\qquad
 \overline R_b^{(N)}
 =\sup_{\xi\ \mathrm{on}\ \R^N}
 \frac{\expt_{h\sim U_b}\loss(h;\xi)}{\E(H_K)} .
\end{equation}

\begin{theorem}[Information cost of order]\label{main}
Let $B=2^{\lceil\log b\rceil}$ and $M=(n+1)/B=2^d$. Then
\begin{equation}\label{count}
 |\fibre_b|=\frac{(M-1)!}{\prod_{j=0}^{d-1}(M/2^{j+1})!}
 =\prod_{i=1}^{d}\binom{2^i-1}{2^{i-1}},
 \qquad I_b=2M-\tfrac14 d^2+O(d).
\end{equation}
There are absolute constants $c,C>0$ such that for every $K,b$,
\begin{equation}\label{central}
 cI_b\le\log R_b\le CI_b,
\end{equation}
and for sufficiently large $M$, also $\log\overline R_b^{(1)}\ge cI_b$.
Moreover, uniformly over all $K,b$ as $M\to\infty$,
\begin{equation}\label{sharprate}
 \frac{\log R_b}{I_b}=\frac{p}{2}+O\!\left(\frac{\log^2 M}{M}\right)
 \longrightarrow \frac{p}{2}=0.63577\ldots
\end{equation}
\end{theorem}

Thus every bit of unrecovered order costs $p/2$ bits of worst-case
precision asymptotically, whether $b$ is fixed or grows with $n$ so that
$b=o(n)$. In particular, matching all window counts up to length
$\lfloor\sqrt n\rfloor$ still leaves a factor $2^{(p+o(1))\sqrt n}$ in
worst-case error and $2^{\Theta(\sqrt n)}$ in one-dimensional expected
error; no finite-window constraint of horizon $b=o(n)$ can stabilize
momentum-free acceleration.

Section~\ref{sec:fibre} identifies precisely what the counts miss: a
short Silver block $P$ recurs at fixed spacing $B$, while the $M-1$
longer steps separating these copies can be freely permuted.
Section~\ref{sec:error} combines the block certificate with gradient
co-coercivity to prove the sharp upper bound in~\eqref{sharprate}, and
uses a clipped quadratic on $\R$ for the expectation bound.

The count $I_b$ prices full recovery of the order. Auditing a
performance bound is a weaker task, yet Section~\ref{sec:bridge} shows
that a randomized verifier reading positioned $b$-windows still needs
$\Theta(M)$ inspections. The key is a two-dimensional Moreau-cone
instance (Lemma~\ref{trigger}) on which a large final error is
equivalent to a prefix containing an excess of long steps. Combining this
test with a predictable urn inequality yields both the large-deviation
exponent in Theorem~\ref{ldp} and the exact $q$th-moment and expected
exponent $\log\overline R_b^{(N)}/I_b\to 0.35057\ldots$ for every $N\ge2$
(Theorem~\ref{thm:moments}).

\subsection{The self-similarity paradox across decks}
To compare the Silver deck against general decks of the same step
multiset, draw $X$ uniformly from $\X_K=\fibre_1$ and observe
$Y=\Deck_b(X)$. For each deck $y$ in the range $\Y=\Deck_b(\X_K)$ put
\begin{equation}\label{info}
 f_y=|\{x\in\X_K:\Deck_b(x)=y\}|,\qquad V(y)=\log f_y .
\end{equation}
Given $Y=y$, the schedule $X$ is uniform on its fibre of size $f_y$, so
$V(y)$ is the number of missing bits up to rounding. Write
$\HH(q)=-\sum_i q_i\log q_i$, with $0\log0=0$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lllll@{}}
\toprule
Window scale $b$ & Silver fibre $I_b$ & Error $\log R_b$ & Typical $\expt V(Y)$ & Largest $\max_y V(y)$ \\
\midrule
$b=1$ ($\fibre_1=\X_K$) & $2n+O(\log^2 n)$ & $pn+O(\log n)$ & $2n+O(\log^2 n)$ & $2n+O(\log^2 n)$ \\
$1\ll b\ll\log n$ & $(2+o(1))n/B$ & $(p+o(1))n/B$ & $2n-o(n)$ & $2n-o(n)$ \\
$\tfrac12\log n+t\sqrt{\log n}$ & $\Theta(n/\log n)$ & $\Theta(n/\log n)$ & $2\Phi(-2t)n+o(n)$ & $2n-o(n)$ \\
$c\log n$ ($c>1/2$) & $\Theta(n/\log n)$ & $\Theta(n/\log n)$ & $o(n)$ & $\min\{2,1/c\}n+o(n)$ \\
$n^\alpha$ ($0<\alpha<1$) & $\Theta(n^{1-\alpha})$ & $(p/2+o(1))I_b$ & $o(n)$ & $O(n^{1-\alpha}\log n)$ \\
\bottomrule
\end{tabular}
\caption{Missing order information $V(y)=\log|\Deck_b^{-1}(y)|$ across
window scales $b$ for the Silver deck $y_\star=\Deck_b(H_K)$, a uniform
permutation $X\sim\operatorname{Unif}(\X_K)$ and the largest fibre,
paired with worst-case log error ratio $\log R_b$ on $\fibre_b$.}\label{tab:regimes}
\end{table}

Table~\ref{tab:regimes} summarizes a reversal between the Silver deck
and a typical permutation. For $1\ll b\ll\log n$, a random permutation
still leaves $\sim2n$ bits undetermined because short contexts repeat
heavily, whereas $H_K$ already locks a $1-1/B$ fraction of its steps into
rigid blocks and drops to $I_b=\Theta(n/b)$. Once $b$ crosses
$\tfrac12\log n$, typical contexts in a random permutation become unique
and $\expt V(Y)/n=\HH(X\mid Y)/n$ collapses to zero; yet the $M$
identical blocks of $H_K$ act as repeated de~Bruijn hubs of length
$B-1\ge b-1$ that insulate the separating markers from one another,
keeping $I_b=\Theta(n/b)$ polynomially large all the way to $b=n/2$.

Section~\ref{sec:atg} prices this fibre heterogeneity in arithmetic
tensor geometry~\cite{ATG,L2,L3}. Jointly encoding $X$ from $Y$ and a
lossless correction at relative price $\ell>0$ per correction bit has
exact cost $\cost_{\rm ex}(\ell)=\log\sum_y f_y^\ell$ and robust cost
$\cost_{\rm rob}(\ell)=\HH(Y)+\ell\HH(X\mid Y)$, the tangent to
$\cost_{\rm ex}$ at $\ell=1$ (Theorem~\ref{prices}). Near
$b=\tfrac12\log n$ the exact curve develops a corner right at $\ell=1$,
and the robust tangents sweep out its open subdifferential.

\begin{theorem}[Logarithmic windows]\label{introgauss}
Put $L=\log n$ and let $\Phi$ denote the standard normal distribution
function. For fixed $t\in\R$, if $b=L/2+t\sqrt L+o(\sqrt L)$, then
\begin{equation}\label{transition}
 I_b=\Theta(n/L),\qquad
 \frac{\HH(X\mid Y)}{n}\longrightarrow 2\Phi(-2t),\qquad
 \frac{\max_y V(y)}{n}\longrightarrow 2 .
\end{equation}
At each fixed price $\ell>0$ the exact and robust arithmetic tensor
costs of Section~\ref{sec:atg} satisfy
\[
 \frac{\cost_{\rm ex}(\ell)}n\longrightarrow 2\max\{1,\ell\},\qquad
 \frac{\cost_{\rm rob}(\ell)}n\longrightarrow
 2+2(\ell-1)\Phi(-2t).
\]
\end{theorem}

\subsection{Related work}
The analysis of Silver stepsizes originates in~\cite{AP}, with recursive
composition rules developed in~\cite{GSW,ZJ,L1}. Agarwal, Goel and
Zhang~\cite{AGZ} study numerical stability of Chebyshev step orderings
on quadratics. Within the present series,~\cite{L1} establishes split-tree
entropy rigidity at the Silver rate,~\cite{L2} characterizes the R\'enyi
and Hausdorff geometry of step distributions and exhibits two-step
order failures~\cite[Section~6]{L2}, and~\cite{L3} prices merge ties on
ordered binary trees. Here all local window counts up to length $b$ are
prescribed and the global order is either adversarial or random.

General counts of $k$-abelian equivalence classes use Eulerian paths in
de~Bruijn graphs~\cite{KPRW}; the log count of compatible assemblies also
quantifies missing order in shotgun DNA assembly~\cite{SKXCT}. The
critical scale in Theorem~\ref{introgauss} connects to repeated contexts
in strings~\cite{G} and plug-in block entropy thresholds~\cite{Deb},
applied here to conditional entropy of the entire permutation given its
deck. Section~\ref{sec:atg} links lossless side-information coding to
the arithmetic rank obstruction of~\cite{ATG} under the wire conventions
of~\cite{L2,L3}; all required proofs for this geometry are included.

\section{The fibre of a Silver deck}\label{sec:fibre}
Group the dyadic parameters of Theorem~\ref{main} into block parameters
and quotient parameters:
\begin{align*}
 r&=\lceil\log b\rceil,& B&=2^r,& P&=H_r,& A&=\rho^r,\\
 d&=K-r,& M&=2^d=\frac{n+1}{B},& m_j&=\frac{M}{2^{j+1}}\quad(0\le j<d).
\end{align*}
Call the letters at positions $B,2B,\ldots,(M-1)B$ of $H_K$
\emph{markers}. Reading the $2$-adic valuations in~\eqref{silver} gives
\begin{equation}\label{marker}
 H_K=(P,c_1,P,c_2,\ldots,P,c_{M-1},P),\qquad
 c_i=1+A\rho^{\vy(i)-1}.
\end{equation}
All markers strictly exceed every letter of $P$. A marker of
\emph{level} $j$ has value $1+A\rho^{j-1}$, and there are $m_j$ such
markers for $0\le j<d$. When $b=1$ we have $B=1$, $A=1$ and empty $P$;
when $b>n/2$ we have $B=n+1$, $M=1$, $d=0$ and no markers.

\begin{lemma}[Exact fibre]\label{lem:fibre}
The members of $\fibre_b$ are precisely the lists obtained by permuting
the markers in~\eqref{marker}. In particular the fibre is constant
throughout $B/2<b\le B$.
\end{lemma}
\begin{proof}
Any window of length at most $B$ contains at most one marker. For each
marker the surrounding $B-1$ letters on either side form $P$, so moving
it to another marker position preserves all window counts after summing
over the markers. Windows missing all markers are unchanged.

For the converse, induct on $r$. The case $r=0$ ($b=1$) is the one-letter
histogram. For $r\ge1$ put $B'=B/2$. Since $b>B'$, the counts through
length $B'$ first force copies of $H_{r-1}$ separated by a permutation
$(c'_1,\ldots,c'_{2M-1})$ of the $2M-1$ markers at spacing $B'$. For
$M=1$ there is a single marker and nothing further to permute. For
$M\ge2$, among these spacing-$B'$ markers there are $M$ copies of the
smallest value $1+A/\rho^2$ and $M-1$ strictly larger ones. Because
$|H_{r-1}|=B'-1$ and every spacing-$B'$ marker exceeds $\max H_{r-1}$,
the windows of length $B'+1\le b$ whose first and last letters both
exceed $\max H_{r-1}$ are precisely the triples
$(c'_i,H_{r-1},c'_{i+1})$. Their counts in $\Deck_b(h)=\Deck_b(H_K)$
therefore determine the multiset of ordered adjacent marker pairs
$(c'_i,c'_{i+1})$. In $H_K$ the $M$ smallest and $M-1$ larger markers
alternate, so no pair of two smallest markers and no pair of two larger
markers occurs. By the pigeonhole principle, $(c'_1,\ldots,c'_{2M-1})$
must also begin and end with the smallest marker and alternate. Each
pair of $H_{r-1}$ blocks flanking a smallest marker now forms $P$,
leaving precisely the marker freedom in~\eqref{marker}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.435cm,y=.32cm]
\draw[fill=ink!8,draw=ink!35,rounded corners=1.2pt] (6.55,.45) rectangle (10.45,4.95);
\node[ink,font=\scriptsize] at (8.5,5.55) {window $b=4$};
\foreach \row/\tag in {0/{H_5},-9/{h}} {
 \node[left] at (-.05,\row+1.7) {$\tag$};
 \foreach \i in {1,...,31} {
  \pgfmathtruncatemacro{\j}{mod(\i,4)}
  \ifnum\j=0
   \pgfmathtruncatemacro{\k}{int(\i/4)}
   \ifnum\row=0
    \pgfmathtruncatemacro{\hh}{3+(mod(\k,2)==0)+(\k==4)}
   \else
    \pgfmathtruncatemacro{\hh}{3+(\k<4)+(\k==1)}
   \fi
   \draw[ink,line width=2.1pt] (\i,\row)--(\i,\row+\hh);
   \node[above,inner sep=1.1pt,ink,font=\scriptsize] at (\i,\row+\hh)
    {\the\numexpr\hh-3\relax};
  \else
   \pgfmathtruncatemacro{\hh}{1+(\j==2)}
   \draw[black!40,line width=1.65pt] (\i,\row)--(\i,\row+\hh);
  \fi
 }
 \draw[black!55] (.4,\row)--(31.6,\row);
}
\draw[black!55,thick] (29,-.35)--(29,-.68)--(31,-.68)--(31,-.35);
\node[below,font=\scriptsize,black!70] at (30,-.66) {$P=H_2$};
\node[below,font=\scriptsize,black!65] at (1.1,-.28) {$S_i\!:\ 0$};
\foreach \x/\s in {4/-1,8/-1,12/-2,16/-1,20/-2,24/-2,28/-3}
 {\node[below,font=\scriptsize,black!65] at (\x,-.28) {$\s$};}
\node[below,font=\scriptsize,rust] at (1.1,-9.28) {$S_i\!:\ 0$};
\foreach \x/\s in {4/1,8/1,12/1,16/0,20/-1,24/-2,28/-3}
 {\node[below,font=\scriptsize,rust] at (\x,-9.28) {$\s$};}
\end{tikzpicture}
\caption{Two schedules in $\fibre_4$ ($K=5$, $B=4$, $M=8$). Bar heights
show $\vy(i)+1$ carried along with each step; numbers above navy bars
give marker levels $j_k$, and every grey triple is $P=(\sqrt2,2,\sqrt2)$.
Any $4$-window meets at most one marker. Numbers below each axis show the
prefix walk $S_i$ of~\eqref{walk}, reaching maxima $T=0$ on $H_5$ and
$T=1$ on $h$. Here $|\fibre_4|=7!/(4!\,2!)=105$.}\label{figure:markers}
\end{figure}

\begin{proof}[Proof of \eqref{count}]
Counting multiset permutations of the $M-1$ markers gives the factorial
formula, with the empty product equal to one at $d=0$. Repeatedly
splitting off the $2^{i-1}$ lowest-level markers among $2^i-1$ slots
gives the binomial product: passing from spacing $B$ to $2B$ specifies
which $M/2$ of the $M-1$ markers have level zero, leaving the same
problem with $M$ halved. Writing
$\binom{2^i-1}{2^{i-1}}=\frac12\binom{2^i}{2^{i-1}}$ and applying
$\binom{2m}{m}=2^{2m}(\pi m)^{-1/2}(1+O(m^{-1}))$ for $m=2^{i-1}$ yields
\[
 I_b=\sum_{i=1}^d\Bigl(2^i-1-\tfrac12(i-1)-\tfrac12\log\pi+O(2^{-i})\Bigr)
    =2M-\tfrac14 d^2-\tfrac{3+2\log\pi}{4}\,d+O(1),
\]
showing in particular that the quadratic correction in $d=\log M$ is sharp.
\end{proof}

For example, the deck of $H_5$ in Figure~\ref{figure:markers} leaves
$105$ compatible orders at $b=3,4$, three at $5\le b\le8$, and one at
$b\ge9$. Because every marker exceeds $\max P$, the recursive largest-step
split tree of~\cite{L1} applied to any $h\in\fibre_b$ makes its top
$M-1$ cuts precisely at the markers and leaves $M$ intact copies of
$P=H_r$, whose internal splits have zero relative-entropy deficit.

\section{Final error in the Silver fibre}\label{sec:error}
We now prove the upper bounds in~\eqref{central} and~\eqref{sharprate},
the one-dimensional expectation lower bound for $\overline R_b^{(1)}$,
and uniformity for small $M$; the matching worst-case lower bound
for~\eqref{sharprate} will follow immediately from Lemma~\ref{trigger} in
Section~\ref{sec:bridge}. Note that $W=AM^p$ and $\sum_{h_i\in P}h_i=A-1$
for a single copy of $P$, by induction on~\eqref{silver}.

\subsection{Sharp upper bound via co-coercivity}
Suppose a copy of $P$ sends $x$ to $z$, and write $v=\nabla f(z)$.
The block certificate of Appendix~\ref{app:cert} gives
\begin{equation}\label{block}
 \norm{z-v-x_\star}^2+A^2\norm v^2\le\norm{x-x_\star}^2,\qquad
 2(f(z)-f(x_\star))\le\frac{\norm{x-x_\star}^2}{2A-1}.
\end{equation}
In the notation of Appendix~\ref{app:cert}, put $u_z=z-v$; adding
$B(z,x_\star)\ge0$ and $B(x_\star,z)\ge0$ gives co-coercivity
$\ip{u_z-x_\star}{v}\ge0$. After a marker $c=1+A\rho^{j-1}$ of level $j$,
dropping this nonpositive cross-term and applying~\eqref{block} gives
\begin{align}
 \norm{(u_z-x_\star)-A\rho^{j-1}v}^2
 &=\norm{u_z-x_\star}^2-2A\rho^{j-1}\ip{u_z-x_\star}{v}
   +\rho^{2(j-1)}A^2\norm v^2 \notag\\
 &\le\max\{1,\rho^{2(j-1)}\}\bigl(\norm{u_z-x_\star}^2+A^2\norm v^2\bigr)
  \le\max\{1,\rho^{2(j-1)}\}\norm{x-x_\star}^2.\label{markerstep}
\end{align}
Markers of levels $0$ and $1$ do not expand this distance (equality holds
on $f\equiv0$ for $j=0$ and on $f(x)=\norm x^2/2$ for $j\ge1$). For
$d\ge2$ ($M\ge4$) we have
$2\sum_{j=2}^{d-1}(j-1)m_j=M\sum_{k=1}^{d-2}k2^{-k-1}=M-2d$. Applying
\eqref{markerstep} across all $M-1$ markers and the second bound
of~\eqref{block} on the final copy of $P$ gives the order-independent
estimate
\begin{equation}\label{product}
 R_b\le \frac{2AM^p-1}{2A-1}\prod_{j=2}^{d-1}\rho^{2(j-1)m_j}
   =\frac{2AM^p-1}{2A-1}\,M^{-2p}\rho^M
   \le 2M^{-p}\rho^M \qquad (M\ge4),
\end{equation}
while $R_b=1$ for $M=1,2$. Since $I_b=2M+O(\log^2 M)$, taking binary
logarithms yields $\log R_b\le pM+O(\log M)=\bigl(\tfrac p2+O(M^{-1}\log^2 M)\bigr)I_b$,
uniformly in $K$ and $b$.

\subsection{A single function on the line for random orders}
A lower bound on $R_b$ requires only one bad order; for the expected
ratio $\overline R_b^{(1)}$ we need an event large enough to pay for its
own rarity on a single function chosen before the draw.

Suppose $d$ is sufficiently large. Call levels $j\ge6$ large; there are
$m=M/64-1$ large markers. Let $E$ be the event that they occupy the
first $m$ marker positions and the largest of them sits at position $m$.
Under $U_b$,
\begin{equation}\label{rare}
 \Prob(E)=\frac{1}{m\binom{M-1}{m}}
       \ \ge\ \frac{1}{M(64e)^{M/64}},
\end{equation}
using $\binom{M-1}{m}\le\binom{M}{M/64}\le(64e)^{M/64}$.

Start at $x_0=1$. On the quadratic with derivative $x/(2A)$ the
multiplier of $P$ is
\[
 Q=\prod_{h_i\in P}\bigl(1-h_i/(2A)\bigr)\ge1-\frac{A-1}{2A}\ge\tfrac12 ,
\]
and every prefix of $P$ contracts in absolute value or leaves it
unchanged. For a large marker $c$, the pair $(P,c)$ multiplies the
absolute iterate by
\[
 Q\bigl(c/(2A)-1\bigr)\ \ge\ \rho^5/4-1/2>16 .
\]
Let $D$ be the product of these multipliers over all large markers other
than the largest; $D$ is constant on $E$ and satisfies $D\ge16^{m-1}$.

Now take the $1$-smooth convex function on $\R$ with $f(0)=0$ and
\begin{equation}\label{huber}
 f'(x)=\frac{1}{2A}\clip(x,-D,D),\qquad
 \clip(x,l,u)=\min\{u,\max\{x,l\}\}.
\end{equation}
Until the largest marker, the trajectory on $E$ agrees with the
quadratic, because the absolute iterates at the ends of the first $m-1$
pairs increase to $D$ while intervening partial blocks contract. The
largest marker $1+AM^p/\rho^2$ then sends the iterate to absolute value
at least
\[
 D\left(\frac{M^p}{4\rho^2}-\frac12\right).
\]
The remaining steps after position $m$ have total sum at most
\[
 MA+\sum_{j=0}^5 m_jA\rho^{j-1}=MA(\rho/2)^6<4MA ,
\]
since each remaining marker contributes one plus its excess, the
remaining copies of $P$ contribute $A-1$ each, and the sum telescopes
via $1/(2\rho)=\rho/2-1$. Because $|f'|\le D/(2A)$, the tail moves the
iterate by at most $2MD$. As $p>1$, we obtain $|x_n|\ge D$ for all
sufficiently large $M$, uniformly in $A$.

Consequently $2f(x_n)\ge D^2/(2A)$. Multiplying by $(2W-1)\Prob(E)$ gives
\begin{equation}\label{expon}
 \overline R_b^{(1)}
 \ge \frac{M^p\,256^{M/64-2}}{2M(64e)^{M/64}}
 =\frac{M^{p-1}}{2\cdot256^2}\left(\frac4e\right)^{M/64}.
\end{equation}
The strict inequality $4/e>1$ is where quadratic amplification beats the
information cost $-\log\Prob(E)$ of specifying the prefix event.
(Retaining each individual level multiplier for $j\ge5$ in place of the
uniform floor $16$ sharpens the exponent in~\eqref{expon} from
$0.0087\,M$ to $0.0683\,M$ bits.)

\subsection{Small fibres and one-dimensional sharpness}
For $M=1,2$ the fibre is a singleton and $I_b=\log R_b=0$. For $M\ge4$,
place the largest marker first and set $u=M^p/\rho^2\ge1$. The initial
copy of $P$ has scale $A$ and the steps after the first marker have sum
$s=A(M^p-1-u)-1$. On the asymmetric ramp
\[
 f'(x)=\clip\bigl(x,-u/(2s+1),1/A\bigr),\qquad x_0=1,\quad f(0)=0 ,
\]
the initial block $P$ ends at $1/A$, the marker sends it to $-u$, and
the tail stays on the negative plateau. Thus $2f(x_n)=u^2/(2s+1)$ and
$R_b\ge u^2 M^p/(M^p-1-u)>1$ uniformly in $A$, covering the remaining
finitely many values of $M$ in~\eqref{central}. By contrast, the large-$M$
requirement for $\overline R_b^{(1)}$ in Theorem~\ref{main} cannot be
dropped: at $K=2,b=1$ ($M=4$, $|\fibre_1|=3$, $I_1=\log 3>0$), direct
convex optimization over smooth functions on $\R$ shows
$\overline R_1^{(1)}=1$, attained on the order-invariant flat ramp of
Appendix~\ref{app:cert}.

\begin{remark}[Attaining rate $p/2$ on the line]
When $A=o(M^{p-1})$---in particular at every fixed window length $b$ as
$K\to\infty$---the sharp constant $p/2$ in~\eqref{sharprate} is already
attained on $\R$: taking $f'(x)=\clip(x,-D,D)$ with slope $1$ inside
$[-D,D]$, $D=\rho^{M/2-2d+2}$, and ordering marker levels as
$2,\ldots,d-2$, then $d-1$, then $0,1$ keeps all iterates inside
$[-D,D]$ up to the largest marker (Section~\ref{sec:bridge}), jumps to
$|x|=(M^p/\rho^2)D$, and drifts back by at most $MA(\rho/2)^2 D$ in the
tail. Uniformity over arbitrarily large $A$, however, uses a second
coordinate.
\end{remark}

\section{The information in a prefix}\label{sec:bridge}
The mean in~\eqref{expon} is driven by an exponentially rare event. To
separate rare failures from typical ones---and to match~\eqref{product}
uniformly in $A$---we construct a two-dimensional test instance on which
final error is governed directly by the maximum of a prefix walk on
marker levels.

\subsection{From a prefix walk to a final error}
Write $j_1,\ldots,j_{M-1}$ for the marker levels of $h\in\fibre_b$ in
their actual order, and set
\begin{equation}\label{walk}
 S_i=\sum_{k=1}^i(j_k-1),\qquad S_0=0,\qquad T=\max_{0\le i<M}S_i .
\end{equation}
On the scalar quadratic $f(x)=x^2/2$ from $x_0=1$, the absolute iterate
after $k$ steps of $H_K$ is $\rho^{-s_2(k)}$, where $s_2(k)$ counts ones
in the binary expansion of $k$, because $s_2(k)-s_2(k-1)=1-\vy(k)$.
In particular, a copy of $P=H_r$ multiplies the absolute iterate by $1/A$
without any prefix of $P$ exceeding the entry magnitude, and a marker of
level $j$ then multiplies it by $A\rho^{j-1}$. Their product $\rho^{j-1}$
is independent of $A$, so the absolute iterate just after marker $i$ is
$\rho^{S_i}$. The terminal sum $S_{M-1}=-d$ is invariant under
permutation, whereas the peak excursion $\rho^T$ depends strongly on
order (Figure~\ref{figure:markers}).

The next construction adds a second coordinate as a low-curvature
ratchet that captures the first excursion of $|x|$ past $\rho^{a-1}$.

\begin{lemma}[A final-error test]\label{trigger}
For every integer $a\ge1$ there is an instance $\xi_a$ on $\R^2$, fixed
before the order is chosen, for which $G_a(h)=\loss(h;\xi_a)/\E(H_K)$
satisfies
\begin{equation}\label{triggerbound}
 T<a\ \Longrightarrow\ G_a=(2W-1)/W^2,\qquad
 T\ge a\ \Longrightarrow\ G_a\ge c_0\rho^{2a},
 \quad c_0=(1-\rho^{-1})^2/128 .
\end{equation}
\end{lemma}
\begin{proof}
Set $D=\rho^{a-1}$, $\mu=1/(2W)$ and define the closed convex cone
$C=\{(u,v)\in\R^2:v\le0,\ |u|\le D-v\}$ together with the Moreau-type
objective
\[
 f(z)=\frac{\mu}{2}\norm z^2+(1-\mu)\max_{w\in C}\Bigl\{\ip zw-\tfrac12\norm w^2\Bigr\}
     =\frac{1}{2}\norm z^2-\frac{1-\mu}{2}\operatorname{dist}(z,C)^2.
\]
The unique maximizer in the middle expression is the Euclidean projection
$\Pi_C z$. Firm nonexpansiveness of $\Pi_C$ gives the $1$-Lipschitz
gradient $\nabla f(z)=\mu z+(1-\mu)\Pi_C z$, so $f$ is convex and
$1$-smooth with $f(z)\ge\mu\norm z^2/2$ and $f(0)=0$.

Start at $z_0=(1,0)$. As long as $|x|\le D$ and $y=0$, we have
$(x,0)\in C$ and $\nabla f(x,0)=(x,0)$, matching the scalar quadratic.
If $T<a$, the integer exponents $S_i$ never exceed $a-1$, every step
stays in $[-D,D]\times\{0\}$, and the run ends at $(\pm W^{-1},0)$,
giving the first formula. If $T\ge a$, the first crossing lands at
$(x,0)$ with $|x|\ge\rho^a=\rho D$. Because $S_{M-1}=-d\le0<a$, this
crossing occurs strictly before the last step, so at least one step of
size $h\ge1$ follows. For $|x|>D$, projecting $(x,0)$ onto the $45^\circ$
ray $|u|=D-v$ ($v\le0$) gives second coordinate $v=-(|x|-D)/2$
(Figure~\ref{fig:cone}, left). The very next step therefore creates
$y\ge h(1-\mu)(|x|-D)/2\ge(|x|-D)/4$. At every subsequent step of size
$h$, the projection $\Pi_C z$ has nonpositive second coordinate, whence
$y^+\ge(1-\mu h)y$. Since the remaining step sizes sum to at most $W-1$,
these factors have product at least $1-\mu(W-1)\ge1/2$. Thus
$y_n\ge(1-\rho^{-1})\rho^a/8$, and $2f(z_n)/\E(H_K)\ge(2W-1)\mu y_n^2\ge c_0\rho^{2a}$.
\end{proof}

\begin{proof}[Proof of \eqref{sharprate}]
For $M\ge8$ ($d\ge3$), placing all markers of levels $j\ge2$ before those
of levels $0$ and $1$ gives $T=\sum_{j=2}^{d-1}(j-1)m_j=M/2-d\ge1$.
Applying Lemma~\ref{trigger} with $a=M/2-d$ yields
$R_b\ge G_a(h)\ge c_0\rho^{M-2d}=c_0 M^{-2p}\rho^M$, where $c_0$ is
independent of $A$ and $B$. Combining this lower bound with~\eqref{product}
and~\eqref{count} proves~\eqref{sharprate}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small]
 \begin{scope}[x=1.45cm,y=1.32cm]
  \fill[ink!8] (-1.85,-1.05)--(-0.8,0)--(0.8,0)--(1.85,-1.05)--cycle;
  \draw[->] (-2.02,0)--(2.12,0) node[right] {$u$};
  \draw[->] (0,-1.15)--(0,1.02) node[above] {$v$};
  \draw[ink,line width=1.2pt] (-1.85,-1.05)--(-0.8,0)--(0.8,0)--(1.85,-1.05);
  \draw (0.8,.05)--(0.8,-.05) node[below,font=\scriptsize] {$D$};
  \draw (-0.8,.05)--(-0.8,-.05) node[below,font=\scriptsize] {$-D$};
  \node[ink,font=\scriptsize] at (-0.54,-0.82) {$C:\,\nabla f=z$};
  \fill[rust] (1.64,0) circle (1.6pt) node[above,font=\scriptsize] {$(x,0)$};
  \fill[ink] (1.22,-0.42) circle (1.5pt);
  \node[ink,font=\scriptsize,anchor=north east,inner sep=1pt] at (1.16,-0.45) {$\Pi_C(x,0)$};
  \draw[densely dashed,black!65] (1.64,0)--(1.22,-0.42);
  \fill[rust] (0.52,0.56) circle (1.6pt);
  \draw[->,rust,line width=1.1pt] (1.64,0) .. controls (1.18,0.34) and (0.82,0.48) .. (0.52,0.56);
  \node[rust,font=\scriptsize,anchor=west] at (0.58,0.62) {$y>0$ ratchet};
 \end{scope}
 \begin{scope}[shift={(5.55cm,-1.32cm)},x=5.6cm,y=3.08cm]
  \draw[black!15] (0,0.68872)--(0.5,0.68872) (0.5,0)--(0.5,0.68872);
  \draw[->] (0,0)--(0.56,0) node[right] {$\delta$};
  \draw[->] (0,0)--(0,0.82) node[above] {bits / marker};
  \foreach \x/\lbl in {0.25/{1/4},0.5/{1/2}}
   {\draw (\x,0)--(\x,-.022) node[below,font=\scriptsize] {$\lbl$};}
  \foreach \y/\lbl in {0.35/{0.35},0.68872/{\tfrac34\hbin(\tfrac13)}}
   {\draw (0,\y)--(-.012,\y) node[left,font=\scriptsize] {$\lbl$};}
  \draw[ink,line width=1.45pt] plot[smooth] coordinates {
   (0.0000,0.00000) (0.0200,0.00058) (0.0400,0.00232) (0.0600,0.00523)
   (0.0800,0.00936) (0.1000,0.01473) (0.1200,0.02140) (0.1400,0.02943)
   (0.1600,0.03890) (0.1800,0.04988) (0.2000,0.06249) (0.2200,0.07684)
   (0.2400,0.09307) (0.2600,0.11134) (0.2800,0.13185) (0.3000,0.15483)
   (0.3200,0.18056) (0.3400,0.20940) (0.3600,0.24179) (0.3800,0.27828)
   (0.4000,0.31965) (0.4200,0.36695) (0.4400,0.42177) (0.4600,0.48677)
   (0.4800,0.56740) (0.4900,0.61796) (0.4960,0.65511) (0.5000,0.68872)};
  \draw[rust,densely dashed,line width=1.05pt] plot[smooth] coordinates {
   (0.0000,0.00000) (0.0500,0.00361) (0.1000,0.01443) (0.1500,0.03246)
   (0.2000,0.05771) (0.2500,0.09017) (0.3000,0.12984) (0.3500,0.17673)
   (0.4000,0.23083) (0.4500,0.29215) (0.5000,0.36067)};
  \fill[ink] (0.5,0.68872) circle (1.55pt);
  \node[ink,font=\scriptsize,anchor=east] at (0.38,0.45) {$\mathcal I(\delta)$};
  \node[rust,font=\scriptsize,anchor=west] at (0.37,0.11) {$\delta^2/\ln 2$};
 \end{scope}
\end{tikzpicture}
\caption{Left: in Lemma~\ref{trigger}, an excursion $|x|\ge\rho^a>D$ on
the horizontal axis projects onto the sloping boundary $|u|=D-v$ of $C$,
kicking the iterate into $y>0$ where $\Pi_C$ can no longer pull it down.
Right: the exact mutual-information rate function $\mathcal I(\delta)$
of Theorem~\ref{ldp} (solid) versus its quadratic tangent
$\delta^2/\ln2$ (dashed), reaching $\tfrac34\hbin(\tfrac13)\approx0.6887$
as $\delta\uparrow1/2$.}\label{fig:cone}
\end{figure}

\subsection{Prefix compositions, error exponents and exact moments}
Fix a prefix of $k$ markers containing $k_j$ of the $m_j$ markers at
level $j$. The number of compatible marker orders is the product of the
multinomial counts on the prefix and suffix,
\begin{equation}\label{splitcount}
 D(\mathbf k)=
 \frac{k!}{\prod_j k_j!}\,
 \frac{(M-1-k)!}{\prod_j(m_j-k_j)!}.
\end{equation}
To express the information gain $\log|\fibre_b|-\log D(\mathbf k)$, let
$J$ have the geometric law $\Prob(J=j)=p_j=2^{-j-1}$ ($j\ge0$) and define
a binary indicator $Z\in\{0,1\}$ conditionally on $J$ by
\[
 \theta_j=\Prob(Z=1\mid J=j)=
 \begin{cases}k_j/m_j&j<d,\\0&j\ge d.\end{cases}
\]
The tail $j\ge d$ has mass $1/M$ and receives bit zero, so
$\Prob(Z=1)=k/M$ and $S_k/M=\expt[(J-1)Z]$. Writing $\hbin$ for binary
entropy in bits, Stirling's estimate gives, uniformly over
$\mathbf k\le\mathbf m$,
\begin{align}
 \log\frac{|\fibre_b|}{D(\mathbf k)}
  &=\log\binom{M-1}{k}-\sum_{j<d}\log\binom{m_j}{k_j}\notag\\
  &=M\left[\hbin(k/M)-\sum_j p_j\hbin(\theta_j)\right]+O(\log^2 M)
   =M\Id(J;Z)+O(\log^2 M),\label{hyper}
\end{align}
since replacing $M-1$ by $M$ costs $\log\frac{M}{M-k}\le\log M$ bits and
each of the $d$ binomial terms costs $O(\log M)$ bits.

\begin{theorem}[Error exponent]\label{ldp}
For $0<\delta<1/2$ put $a=\lceil\delta M\rceil$ and
\[
 \mathcal I(\delta)=
 \inf\bigl\{\Id(J;Z):Z\in\{0,1\},\ \expt[(J-1)Z]\ge\delta\bigr\},
\]
where $J\sim(2^{-j-1})_{j\ge0}$ and the conditional law of $Z$ given $J$
is arbitrary. As $M\to\infty$,
\begin{equation}\label{rateevent}
 -\frac1M\log\Prob_{U_b}\{G_a\ge c_0\rho^{2a}\}
 =-\frac1M\log\Prob_{U_b}\{T\ge a\}
 \longrightarrow \mathcal I(\delta).
\end{equation}
Moreover $\mathcal I(\delta)\sim\delta^2/\ln2$ as $\delta\downarrow0$ and
$\lim_{\delta\uparrow1/2}\mathcal I(\delta)=\tfrac34\hbin(\tfrac13)
=\tfrac34\log3-\tfrac12$.
\end{theorem}
\begin{proof}
For large $M$ the two events in~\eqref{rateevent} coincide by
Lemma~\ref{trigger}, since $(2W-1)/W^2\le2M^{-p}<c_0\rho^2$. The crossing
event $\{T\ge a\}$ is covered by the union over all feasible prefix
compositions $\mathbf k$, of which there are at most
$\prod_{j<d}(m_j+1)=2^{O(\log^2 M)}$. Thus the log size of the union
differs from that of its largest member by $o(M)$, and~\eqref{hyper}
bounds the exponent from below by $\mathcal I(\delta)-o(1)$.

Conversely, mix any feasible conditional law with a small positive
weight on $Z=\one_{\{J\ge2\}}$, whose expectation $\expt[(J-1)Z]=1/2$
makes the constraint strict. Round $m_j\theta_j$ down for $j<d$ and set
the tail to zero. By summability of $(1+j)p_j$ and continuity of $\hbin$,
the gain and mutual information converge to those of the mixed law as
$M\to\infty$, yielding the reverse inequality as the mixing weight tends
to zero.

Write $U=J-1$, so $\expt U=0$ and $\expt U^2=2$. Since
$-\hbin''\ge4/\ln2$, strong concavity and Cauchy--Schwarz give
$\Id(J;Z)\ge2\Var(\theta_J)/\ln2\ge\delta^2/\ln2$ whenever
$\expt[U\theta_J]\ge\delta$. Taking $\theta_J=1/2+\delta G/\expt[UG]$
with $G=U\one_{\{J\le l\}}$ and letting $\delta\downarrow0$, then
$l\to\infty$, gives $\mathcal I(\delta)/\delta^2\to1/\ln2$. Finally, as
$\delta\uparrow1/2$, feasibility forces $\theta_0\to0$ and
$\theta_j\to1$ for all $j\ge2$, while $\theta_1\in[0,1]$ carries zero
drift ($1-1=0$); minimizing
$\hbin\bigl((1+\theta_1)/4\bigr)-\tfrac14\hbin(\theta_1)$ sets
$\theta_1=\Prob(Z=1)=1/3$ and gives $\tfrac34\hbin(1/3)$.
\end{proof}

In fact the variational problem for $\mathcal I(\delta)$ admits an exact
convex-dual parameterization that simultaneously governs worst-case
moments across \emph{all} smooth convex instances in dimension $N\ge2$.
For $\lambda>0$ and $r\in[0,1]$ define
\begin{equation}\label{dualpot}
 \Lambda_\lambda(r)=\sum_{j=0}^{\infty}2^{-j-1}
  \log\bigl(1-r+r\,2^{\lambda(j-1)}\bigr),\qquad
 \mathcal I^*(\lambda)=\max_{r\in[0,1]}\Lambda_\lambda(r).
\end{equation}
Writing $\dbin(u\Vert r)=u\log(u/r)+(1-u)\log\bigl((1-u)/(1-r)\bigr)$,
every conditional law $\theta_j=\Prob(Z=1\mid J=j)$ with marginal
$r=\sum_j p_j\theta_j$ satisfies $\Id(J;Z)=\sum_j p_j\dbin(\theta_j\Vert r)$
and the pointwise Gibbs identity
\[
 \lambda(j-1)\theta_j-\dbin(\theta_j\Vert r)
 =\log\bigl(1-r+r\,2^{\lambda(j-1)}\bigr)
  -\dbin\bigl(\theta_j\big\Vert\theta_j(\lambda,r)\bigr),\qquad
 \theta_j(\lambda,r)=\frac{r\,2^{\lambda(j-1)}}{1-r+r\,2^{\lambda(j-1)}}.
\]
Since $(\ln2)r(1-r)\Lambda_\lambda'(r)=\sum_j p_j\theta_j(\lambda,r)-r$,
strict concavity of $\Lambda_\lambda$ with
$\Lambda_\lambda'(0^+)>0>\Lambda_\lambda'(1^-)$ yields a unique maximizer
$r_\star(\lambda)\in(1/3,1/2)$, at which $\theta_j(\lambda,r_\star)$ has
marginal $r_\star$ and attains
$\sup_{0<\delta<1/2}\{\lambda\delta-\mathcal I(\delta)\}=\mathcal I^*(\lambda)$.

To bound arbitrary multi-dimensional instances against the static
hypergeometric weights $D(\mathbf k)/|\fibre_b|$, we isolate a simple
martingale property of without-replacement sampling.

\begin{lemma}[Predictable urn domination]\label{lem:urn}
Draw $(J_1,\ldots,J_L)$ without replacement from an urn with counts
$\mathbf m=(m_0,\ldots,m_{d-1})$, $L=\sum_j m_j$. For any predictable
sequence $r_i=r_i(J_1,\ldots,J_{i-1})\in[0,1]$, draw conditionally
independent bits $Z_i\sim\operatorname{Bernoulli}(r_i)$ before $J_i$ is
revealed, and put $K_j=\sum_{i=1}^L Z_i\one_{\{J_i=j\}}$. Then for every
$\mathbf k\le\mathbf m$ with $k=\sum_j k_j$,
\[
 \Prob(\mathbf K=\mathbf k)\le H(\mathbf m,\mathbf k)
 :=\frac{\prod_j\binom{m_j}{k_j}}{\binom{L}{k}}.
\]
\end{lemma}
\begin{proof}
Induct on $L$, the case $L=0$ being trivial. Set $H(\mathbf m,\mathbf k)=0$
whenever some $k_j\notin[0,m_j]$. Conditioning on $(Z_1,J_1)$ and applying
the induction hypothesis to the residual urn $\mathbf m-e_j$ gives
\[
 \Prob(\mathbf K=\mathbf k)\le
 (1-r_1)\sum_{j:m_j>0}\frac{m_j}{L}H(\mathbf m-e_j,\mathbf k)
 +r_1\sum_{j:m_j>0}\frac{m_j}{L}H(\mathbf m-e_j,\mathbf k-e_j).
\]
For $k<L$ the first sum equals
$\sum_j\frac{m_j-k_j}{L-k}H(\mathbf m,\mathbf k)=H(\mathbf m,\mathbf k)$,
and for $k=L$ it vanishes; for $k>0$ the second sum equals
$\sum_j\frac{k_j}{k}H(\mathbf m,\mathbf k)=H(\mathbf m,\mathbf k)$, and
for $k=0$ it vanishes.
\end{proof}

\begin{theorem}[Exact moment exponents in dimension at least two]\label{thm:moments}
For every integer $N\ge2$ and real $q\ge1$, uniformly as $M\to\infty$,
\begin{equation}\label{moments}
 \lim_{M\to\infty}\frac{1}{I_b}\log
 \sup_{\xi\ \mathrm{on}\ \R^N}
 \expt_{U_b}\!\left[\left(\frac{\loss(h;\xi)}{\E(H_K)}\right)^q\right]
 =\frac{\mathcal I^*(2pq)}{2}
 =\frac{1}{2}\max_{r\in[0,1]}\sum_{j=0}^{\infty}
  2^{-j-1}\log\bigl(1-r+r\,\rho^{2q(j-1)}\bigr).
\end{equation}
In particular, at $q=1$,
$\lim_{M\to\infty}(\log\overline R_b^{(N)})/I_b=\mathcal I^*(2p)/2=0.35057\ldots$
for every $N\ge2$.
\end{theorem}
\begin{proof}
For the lower bound, fix $0<\delta<1/2$ and evaluate the $q$th moment on
$\xi_{\lceil\delta M\rceil}$ in $\R^2$. By Lemma~\ref{trigger} and
Theorem~\ref{ldp}, the crossing event contributes at least
$2^{(2pq\delta-\mathcal I(\delta))M-o(M)}$; optimizing over $\delta$
gives $\tfrac12\mathcal I^*(2pq)$ after dividing by $I_b\sim2M$.

For the upper bound, fix any instance $\xi=(f,x_\star,x_0)$ on $\R^N$.
Let $X_0=x_0$, let block $P$ send $X_{i-1}$ to $z_i$, and let marker $i$
of level $J_i$ send $z_i$ to $X_i$ ($1\le i\le L=M-1$). Put
$u_i=z_i-\nabla f(z_i)-x_\star$ and $w_i=A\nabla f(z_i)$. Co-coercivity
$\ip{u_i}{w_i}\ge0$ and~\eqref{block} yield
$\norm{X_i-x_\star}^2\le\norm{X_{i-1}-x_\star}^2(1-r_i+r_i\rho^{2(J_i-1)})$
with predictable ratio $r_i=\norm{w_i}^2/(\norm{u_i}^2+\norm{w_i}^2)\in[0,1]$
($r_i=0$ if $u_i=w_i=0$). By convexity of $t\mapsto t^q$ ($q\ge1$),
$(1-r_i+r_i\rho^{2(J_i-1)})^q\le1-r_i+r_i\rho^{2q(J_i-1)}$. Applying the
second bound of~\eqref{block} on the final copy of $P$ and
Lemma~\ref{lem:urn} gives
\[
 \expt_{U_b}\!\left[\left(\frac{\loss(h;\xi)}{\E(H_K)}\right)^q\right]
 \le(2M^p)^q\sum_{\mathbf k\le\mathbf m}
    \frac{D(\mathbf k)}{|\fibre_b|}\,\rho^{2q\sum_{j<d}(j-1)k_j}.
\]
There are $2^{O(\log^2 M)}$ terms, and by~\eqref{hyper} and the Gibbs
bound each has binary logarithm at most $M\mathcal I^*(2pq)+O(\log^2 M)$.
\end{proof}

\subsection{Typical excursions}
Theorem~\ref{ldp} sends $M\to\infty$ at fixed $\delta>0$. Allowing the
threshold to grow more slowly than $\sqrt M$ produces failure with
probability tending to one on a single two-dimensional instance.

\begin{proposition}\label{typical}
For positive integers $a_M=o(\sqrt M)$ one has
$\Prob_{U_b}(T\ge a_M)\to1$. In particular, taking
$a_M=\lfloor M^{1/3}\rfloor$ gives a single instance on $\R^2$ at each
size whose error ratio is at least $c_0\rho^{2a_M}$ with probability
tending to one.
\end{proposition}
\begin{proof}
Assign independent uniform priorities in $[0,1]$ to the $M-1$ markers;
sorting by priority generates $U_b$. For fixed $k\ge2$, partition
$[0,1]$ into $k$ equal bins and let $N_r$ count the markers with priority
in $[0,r/k]$ ($1\le r\le k$). The bin increments divided by $\sqrt{2M}$
converge in law to a centred Gaussian vector with covariance
$k^{-1}I-k^{-2}\mathbf1\mathbf1^\top$: each bin has mean
$-d/(k\sqrt{2M})\to0$, total normalized variance
$\sum_{j<d}m_j(j-1)^2/(2M)\to1$, and maximum jump $O(d/\sqrt M)$, so the
triangular-array central limit theorem applies to all linear combinations.

In the Gaussian limit the $k$ increments sum to zero, are cyclically
exchangeable, and have almost surely distinct partial sums before time $k$.
Exactly one of the $k$ cyclic rotations puts all first $k-1$ partial sums
below zero, so that event has probability $1/k$. Because each cumulative
bin sum equals $S_{N_r}\le T$ and $a_M/\sqrt{2M}\to0$, we obtain
$\limsup_{M\to\infty}\Prob(T<a_M)\le\limsup_{M\to\infty}
\Prob(\max_{1\le r<k}S_{N_r}<a_M)=1/k$. Let $k\to\infty$.
\end{proof}

\subsection{Verification by inspecting positions}
Suppose an auditor knows $\Deck_b(h)=\Deck_b(H_K)$ and may adaptively
query positioned windows of length at most $b$. Fix $C>1$. The auditor
must accept $H_K$ and reject every $h\in\fibre_b$ with
$\E(h)>C\E(H_K)$, each with error probability at most $1/3$.

\begin{corollary}\label{inspection}
The minimum expected number of window queries on $H_K$ is $\Theta_C(M)$
as $M\to\infty$, even for randomized verifiers.
\end{corollary}
\begin{proof}
Querying all $M-1$ marker positions checks equality to $H_K$.
Conversely, fix $j\ge2$ with $c_0\rho^{2(j-1)}>C$. On $H_K$ we have
$S_{M/2}=-s_2(M/2)=-1$. For large $M$, the second half ($M/2<i<M$)
contains $M/2^{j+2}$ level-$j$ markers; pair each with a distinct
level-zero marker in the first half. Swapping one such pair produces
$h'\in\fibre_b$ with $S_{M/2}=j-1$, so $\E(h')>C\E(H_K)$ by
Lemma~\ref{trigger}.

Couple the verifier's random coins on $H_K$ and on $h'$. Their transcripts
agree until a query touches one of the two swapped markers, so the
acceptance-probability gap of at least $1/3$ forces the verifier to query
that pair on $H_K$ with probability at least $1/3$. Summing over the
$M/2^{j+2}$ disjoint pairs and noting that any $b$-window touches at most
one marker gives the lower bound.
\end{proof}

\section{The arithmetic cost of recovering an order}\label{sec:atg}
A two-part fixed-length code that transmits the deck $Y=\Deck_b(X)$ and
then identifies $X$ within its fibre needs $\max_y V(y)$ correction bits
in the worst case, while classic lossless coding with side information at
the decoder uses $\HH(X\mid Y)=\expt V(Y)$ bits asymptotically. In
arithmetic tensor geometry~\cite{ATG,L2,L3}, both quantities---and all
exponential moments between them---appear as slopes of a single joint
recovery problem parameterized by the relative price $\ell$ of a
correction bit.

\subsection{The recovery relation}
Let $\pi:\X\to\Y$ be a surjection of finite nonempty sets, with $X$
uniform on $\X$, $Y=\pi(X)$ and fibre sizes $f_y=|\pi^{-1}(y)|$. Our main
application takes $\X=\X_K$ and $\pi=\Deck_b$. Across $m$ independent
instances, a correction map $g$ assigns a label to each $x\in\X^m$; it
is \emph{lossless} if $x\mapsto(\pi^m(x),g(x))$ is injective, where
$\pi^m$ acts coordinatewise. Record the input together with both outputs
in the three-site tensor
\begin{equation}\label{target}
 T_m(g)=\sum_{x\in\X^m}
 e_{\pi^m(x)}^{(o)}\otimes e_x^{(a)}\otimes e_{g(x)}^{(e)} ,
\end{equation}
where $e_i^{(v)}$ denotes a standard basis vector at site $v$. Place the
input at $a=0$, the deck observation at $o=-1$ and the correction at
$e=\ell>0$, so $\ell$ is the wire length of a correction bit relative to
an observation bit.

A wire between sites $v,w$ shares an index of size $F$ via
$\sum_{i=1}^F e_i^{(v)}\otimes e_i^{(w)}$ at cost $|v-w|\log F$, with
costs additive under tensor products. Allow arbitrary real linear maps
locally at each site. Following~\cite[Section~5]{L2}, let $U_m$ be a sum
of $2^{o(m)}$ such local images of wire products, each of cost at most
$C_m$. Exact realization requires $U_m=T_m(g)$. Robust arithmetic
realization~\cite{ATG,L2} allows modular and Euclidean errors
\begin{equation}\label{arith}
 T_m(g)=U_m+2^{z_m}B_m+E_m,\quad
 2^{s_m}U_m,\ B_m\ \text{integral},\quad
 s_m/z_m\to0,\quad \norm{E_m}_F^2=o(|\X|^m)
\end{equation}
for integers $s_m\ge0$, $z_m\ge1$, noting $\norm{T_m(g)}_F^2=|\X|^m$. In
both regimes $g$ must be lossless on \emph{every} input $x\in\X^m$. The
costs $\cost_{\rm ex}(\ell)$ and $\cost_{\rm rob}(\ell)$ are the
corresponding infima of $\limsup_{m\to\infty} C_m/m$ over all lossless
codes $g$ and representations. We take $m\to\infty$ at fixed $\pi$ before
letting $n$ grow.

\subsection{Exponential moments and the mean}
\begin{theorem}[Arithmetic prices]\label{prices}
Write $V=V(Y)=\log f_Y$ and $s=\ell-1$. Numbering the inputs
$1,\ldots,F$ within each size-$F$ fibre of $\pi^m$ is optimal in
both comparisons, and
\begin{align}
 \cost_{\rm ex}(1+s)&=\log|\X|+\log\expt 2^{sV}
                     =\log\sum_y f_y^{1+s}, \label{exact}\\
 \cost_{\rm rob}(1+s)&=\log|\X|+s\expt V
                     =\HH(Y)+(1+s)\HH(X\mid Y). \label{robust}
\end{align}
\end{theorem}
\begin{proof}
Partition $\Y^m$ by product fibre size $F=\prod_{i=1}^m f_{y_i}$. Because
$F$ depends only on letter multiplicities in $y^m$, there are at most
$(m+1)^{|\Y|}$ nonempty blocks. If $N_F$ observation strings have fibre
size $F$, numbering each fibre $1,\ldots,F$ realizes that block via one
wire of size $N_F$ on $(o,a)$ and one wire of size $F$ on $(a,e)$, mapped
bijectively at $a$. By Lemma~\ref{equal} in Appendix~\ref{app:arith}, the
block cost
\[
 L_F=\log N_F+\ell\log F
\]
is also necessary up to $o(m)$ on any block with vanishing relative
squared error: a single summand must simultaneously carry rank across both
cuts even when correction labels are reused across observations.

Exact realization must cover every block, and $\max_F L_F$ differs by
$O_{\Y}(\log(m+1))$ from
\[
 \log\sum_F N_F F^\ell
  =\log\sum_{y^m}\prod_{i=1}^m f_{y_i}^\ell
  =m\log\sum_y f_y^\ell ,
\]
proving~\eqref{exact} via $\Prob(Y=y)=f_y/|\X|$.

For robust realization, block $F$ carries squared-norm fraction
$w_F=N_F F/|\X|^m$, so
\begin{equation}\label{weightprice}
 \frac{L_F}{m}=\log|\X|+s\frac{\log F}{m}+\frac{\log w_F}{m}.
\end{equation}
Under the weights $w_F$, $\log F$ is the sum of $m$ independent copies of
$V$. Retain blocks satisfying $|\log F-m\expt V|\le m^{3/4}$ and
$w_F\ge2^{-\sqrt m}$. By Chebyshev's inequality and the polynomial block
count, the retained blocks carry $1-o(1)$ of the total squared norm and
their normalized costs~\eqref{weightprice} converge uniformly
to~\eqref{robust}. Realizing retained blocks exactly and absorbing the
rest into $E_m$ yields~\eqref{arith}. Conversely, projecting any
representation~\eqref{arith} onto the retained blocks decomposes the
input-site error orthogonally, forcing some retained block to have
vanishing relative squared error; Lemma~\ref{equal} on that block
completes the lower bound.
\end{proof}

At unit price ($\ell=1$) both costs equal $\log|\X|$. Varying $\ell$
extracts the mean and extremal missing information as derivatives,
\begin{equation}\label{slopes}
 \cost_{\rm rob}'(1)=\cost_{\rm ex}'(1)=\expt V,\qquad
 \lim_{\ell\to\infty}\cost_{\rm ex}(\ell)/\ell=\max_y V(y),
\end{equation}
so the robust line is always tangent to the convex exact curve at
$\ell=1$. The same formulas hold if an additional site $c\in(0,\ell)$
must also receive $g(x)$ as in~\cite{L3}, by splitting the $(a,e)$ wire
at $c$ and copying its index (see the remark after Lemma~\ref{equal}).

\subsection{Single-fibre conditioning versus global coding}
On the full ensemble $\X_K$, fibre-size variation across decks separates
$\cost_{\rm ex}$ from $\cost_{\rm rob}$. Restricting $\pi$ instead to a
single deck $y$ eliminates observation variation: $\HH(Y)=0$, $V\equiv V(y)$
is deterministic, and Theorem~\ref{prices} collapses both costs to
$\cost_y(\ell)=\ell V(y)$ (in particular $\cost_{y_\star}(1)=I_b$ for
$y_\star=\Deck_b(H_K)$). If the schedule is further restricted to a
nonempty subset $F\subseteq\pi^{-1}(y)$, the restricted fibre cost
$\cost_{y,F}$ satisfies
\begin{equation}\label{identity}
 \cost_y(\ell)-\cost_{y,F}(\ell)
 =\ell\log(f_y/|F|)=-\ell\log\Prob(X\in F\mid Y=y),
\end{equation}
and Theorem~\ref{prices} guarantees that neither modular nor Euclidean
errors can reduce this single-fibre price.

On the Silver fibre $y_\star$, learning a prefix composition $\mathbf k$
lets one encode the two parts of~\eqref{splitcount} separately, saving
$M\Id(J;Z)+O(\log^2 M)$ bits at unit price by~\eqref{hyper}. Learning
only the large-error event $F=\{G_a\ge c_0\rho^{2a}\}$ leaves the
crossing position unknown, yet for $a=\lceil\delta M\rceil$
($0<\delta<1/2$) Theorem~\ref{ldp} gives
\begin{equation}\label{tensorrate}
 \lim_{M\to\infty}
 \frac{\cost_{y_\star}(\ell)-\cost_{y_\star,F}(\ell)}{M}
 =\ell\,\mathcal I(\delta).
\end{equation}
By contrast, when $a=a_M=o(\sqrt M)$, Proposition~\ref{typical}
and~\eqref{identity} give $\cost_{y_\star}(\ell)-\cost_{y_\star,F}(\ell)=o(1)$
even as $a_M\to\infty$: learning that the two-dimensional error blew up
super-polynomially reveals $o(1)$ bits about the permutation.

\section{The transition for random permutations}\label{sec:transition}
Encode the step $1+\rho^{j-1}$ of the Silver multiset by the letter
$a=j+1\in\{1,\ldots,K\}$, which appears $2^{K-a}$ times in $H_K$.
Because letter $a$ has frequency close to $2^{-a}$ and
$\sum_{a\ge1}a2^{-a}=2$, a typical step carries two bits of composition
entropy and a context of length $b-1$ carries about $2(b-1)$ bits. Under
independent sampling, a context of weight $w$ appears roughly $n2^{-w}$
times; once $2(b-1)>\log n$, typical contexts occur at most once and admit
a unique exit in the de~Bruijn graph.

\subsection{Context weights on a general multiset}
We state the concentration estimate for a uniform permutation $X$ of a
general multiset of length $N$ on $K=O(\log N)$ letters with positive
proportions $r_a$, so that it applies both to $\X_K$ ($N=n$) and to a
shortened multiset ($N=n-q$) in Lemma~\ref{many}. Assume $b\ge2$ (the
case $b=1$ being Stirling's formula), put $l=b-1$ and $L_N=\log N$, and
assign letter weight $w(a)=-\log r_a$, extended additively to words
$w(u)$. Every permutation has total weight $N\HH(r)$. Set
\[
 U_i=X_i\cdots X_{i+l-1},\qquad A_i=X_{i+l}\qquad(1\le i\le N-l).
\]
The deck $\Deck_b(X)$ records all transition counts $(U_i,A_i)$.
Comparing incoming and outgoing degrees of every length-$l$ context
determines the initial and terminal contexts (when equal, their shared
identity is read from any unbalanced intermediate step or common cycle),
and adding back suffixes of the terminal context recovers all window
counts of lengths $1\le k<b$.

\begin{lemma}[Context weights]\label{squeeze}
Suppose $l\sim L_N/2$, $\max_a r_a\le3/4$ and $\HH(r)=O(1)$. If $U$
consists of $l$ independent letters of law $r$ and
\[
 \Prob\{w(U)\le L_N\pm4\log L_N\}\longrightarrow\alpha
 \quad\text{for both signs},
\]
then $V_b=\log|\{x:\Deck_b(x)=\Deck_b(X)\}|$ satisfies
$V_b/N-\alpha\HH(r)\to0$ in $L^1$.
\end{lemma}
\begin{proof}
Set $\tau=4\log L_N$ and
$B_\pm=\sum_{i=1}^{N-l} w(A_i)\one_{\{w(U_i)\le L_N\pm\tau\}}$. It
suffices to establish
\begin{equation}\label{sandwich}
 \expt V_b\ge\expt B_--o(N),\qquad
 V_b\le B_++R,\qquad R\ge0,\quad\expt R=o(N).
\end{equation}

\para{The order given the deck}
Listing the exits of each context in chronological order of use
reconstructs $X$ uniquely by following the next unused exit from $U_1$.
Contexts occurring once have only one exit order. A context whose exits
use $n_a$ copies of letter $a$ admits at most $2^{\sum_a n_a w(a)}$ exit
orderings, since each ordering has probability $\prod_a r_a^{n_a}$ under
i.i.d.\ sampling of law $r$. Thus $V_b\le B_++R$, where $R$ sums the
exit weights over repeated contexts of weight above $L_N+\tau$.

For $k=O(L_N)$ distinct positions, sampling without replacement bounds
the joint law pointwise by the product law times
\[
 \frac{N^k}{N(N-1)\cdots(N-k+1)}=1+O(k^2/N).
\]
Under the product law, two disjoint contexts match at weight above
$L_N+\tau$ with probability at most $2^{-\tau}/N$, while an overlapping
match at offset $0<s<l$ forces $l$ letters from the first $s$ at
probability at most $(3/4)^l$. Since $w(a)\le L_N$, summing over pairs
of positions gives $\expt R=O\bigl(L_N(N2^{-\tau}+Nl(3/4)^l)\bigr)=o(N)$.

\para{The deck without the order}
Call a context $u$ \emph{common} if $w(u)\le L_N-\tau$; at most
$N2^{-\tau}$ contexts are common because $\sum_u 2^{-w(u)}=1$. Record a
header containing $U_1$, $U_{N-l+1}$ and the exit counts $(u,a)$ of every
common context $u$. This header is a deterministic function of
$\Deck_b(X)$ and uses $O(l\log K+KN2^{-\tau}\log(N+1))=o(N)$ bits.

Decompose the remaining unrecorded transitions into maximal paths through
noncommon contexts: start a path at every exit from a common context to a
noncommon one (and at $U_1$ if $U_1$ is noncommon), and terminate each
path as soon as it reaches a common context or the end of the word. If
the terminal context is noncommon, append a stop symbol to the unique
chronological last path (even if empty). Concatenate the exit strings of
these paths in lexicographic order of their known start contexts,
breaking ties by order of occurrence. Although distinct paths may pass
through the same repeated noncommon context, no branching decision is
needed at intersections: for each start context in turn, the decoder
simply consumes successive letters from the concatenated exit stream
until the running context first becomes common or the stop symbol
appears. Summing the traversed transitions with the header's
common-context counts reconstructs $\Deck_b(X)$ without knowing the
chronological order of the paths.

Since the header is a function of $\Deck_b(X)$, it determines $w(U_1)$
and $B_-$. Deleting $U_1$ and all exits from common contexts leaves a
fixed multiset of weight $N\HH(r)-w(U_1)-B_-$. By the list bound and the
$N+1$ stop choices, at most $(N+1)2^{N\HH(r)-w(U_1)-B_-}$ decks share
that header. Thus $\HH(\Deck_b(X)\mid\text{header})\le N\HH(r)-\expt B_-+o(N)$,
and adding $\HH(\text{header})=o(N)$ bounds $\HH(\Deck_b(X))$. Subtracting
from $\HH(X)=N\HH(r)+O(K\log N)$ proves the first bound in~\eqref{sandwich}
via $\expt V_b=\HH(X\mid\Deck_b(X))$.

\para{Concentration}
Total variation distance $O(k^2/N)$ from the product law on $k=O(L_N)$
positions gives $\expt B_\pm/N=\alpha\HH(r)+o(1)$, covariance
$O(L_N^2(l+1)^2/N)$ on disjoint window pairs, and $O(N(l+1))$ overlapping
pairs of covariance $O(L_N^2)$. Thus $B_\pm/N\to\alpha\HH(r)$ in $L^2$.
Since $B_++R-V_b\ge0$ has expectation $o(N)$ by~\eqref{sandwich},
$V_b/N\to\alpha\HH(r)$ in $L^1$.
\end{proof}

\subsection{The Gaussian window and the number of decks}
Return to $X\sim\operatorname{Unif}(\X_K)$, $Y=\Deck_b(X)$ and
$L=\log n$ in the window $b=L/2+t\sqrt L+o(\sqrt L)$. Here
$r_a=(1+1/n)2^{-a}$ ($1\le a\le K$) and $w(a)=a-\log(1+1/n)$, so
\begin{equation}\label{typeentropy}
 \HH(r)=2+O(K/n),\qquad \HH(X)=\log|\X_K|=2n+O(K^2).
\end{equation}
Under $r$, $w(a)$ has variance $2+o(1)$ and bounded third moment, so the
central limit theorem gives
\[
 \frac{L\pm4\log L-l\HH(r)}{\sqrt{l\Var_r(w)}}\longrightarrow-2t,
\]
and Lemma~\ref{squeeze} yields
\begin{equation}\label{gauss}
 \frac{V(Y)}n\longrightarrow 2\Phi(-2t)\quad\text{in }L^1 .
\end{equation}
Monotonicity of $V(Y)$ in $b$ extends the limit to $2$ when
$\limsup b/L<1/2$ and $0$ when $\liminf b/L>1/2$.

Determining $\cost_{\rm ex}(\ell)$ for $0<\ell<1$ also requires the total
deck count $|\Deck_b(\X_K)|$; perturbing the letter composition slightly
pushes the tail past the uniqueness threshold where $\alpha=0$.

\begin{lemma}\label{many}
In the window $b=L/2+t\sqrt L+o(\sqrt L)$, one has
$\log|\Deck_b(\X_K)|=2n+o(n)$.
\end{lemma}
\begin{proof}
Reserve $q=\lfloor nL^{-1/4}\rfloor$ copies of letter $1$ and uniformly
permute the remaining $N=n-q$ letters to form $X'$ with proportions $r'$.
Put $\epsilon=q/n$ and $\theta=(n-1)/(2N)$. Conditioning on $a>1$ and
subtracting $1$ recovers the proportions of $H_{K-1}$, so~\eqref{typeentropy}
gives
\[
 \HH(r')=\hbin(\theta)+\theta\bigl(2+O(K/n)\bigr)
        =2+\epsilon+O(\epsilon^2).
\]
Now $l\HH(r')-\log N=\Theta(L^{3/4})\gg\sqrt L$, so Chebyshev's
inequality gives $\alpha=0$ in Lemma~\ref{squeeze}, whence
$\HH(X'\mid\Deck_b(X'))=o(n)$ and $\log|\Deck_b(\text{tail})|\ge\HH(X')-o(n)=2n-o(n)$.
Prepending $1^q$ to $X'$ loses at most $O(b\log K)=o(n)$ bits, because
$\Deck_b(1^q X')$ together with the first $b$ letters of $X'$ determines
$\Deck_b(X')$ by subtracting prefix and crossing windows. The upper bound
is $\log|\X_K|=2n+O(K^2)$.
\end{proof}

\subsection{The largest fibre and R\'enyi entropies}
\begin{proposition}\label{max}
If $b/\log n\to c\in(0,\infty)$, then
\[
 \lim_{K\to\infty}\frac1n\max_y V(y)=\min\{2,1/c\}.
\]
\end{proposition}
\begin{proof}
Splitting $x\in\X_K$ into $\lceil n/b\rceil$ contiguous blocks of length
at most $b$, each taking one of at most $n$ observed subwords in $y$,
bounds $V(y)\le\lceil n/b\rceil\log n$, while~\eqref{typeentropy} gives
$V(y)\le 2n+O(K^2)$.

Conversely, fix $0<s<\min\{2,1/c\}$, choose a large constant integer $k$
and set $u=2^k-1$. By~\eqref{typeentropy} there are at least
$M_k=\lfloor 2^{us}\rfloor$ distinct permutations of $H_k$. Concatenate
$2^{K-k}$ freely chosen words from this size-$M_k$ dictionary (consuming
all copies of letters $1,\ldots,k$ in $H_K$) and append the remaining
letters $>k$ in a fixed order. This produces $M_k^{2^{K-k}}$ distinct
schedules in $\X_K$. Every $b$-window inside the dictionary prefix takes
at most $u M_k^{\lceil b/u\rceil+1}=O_k(2^{bs})$ shapes, so its entire
count table costs $O_k(2^{bs}\log n)=o(n)$ bits since $cs<1$; crossing
windows depend only on the last $b$ letters of the prefix ($O_k(b)=o(n)$
bits), and the deterministic suffix has length $2^{K-k}-1\ge b$ for large
$K$. By pigeonhole some deck in this family has log fibre size at least
$2^{K-k}\log M_k-o(n)$. Divide by $n$ and let $K\to\infty$, $k\to\infty$,
and $s\uparrow\min\{2,1/c\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{introgauss}]
Theorem~\ref{main}, \eqref{gauss} and Proposition~\ref{max} give
\eqref{transition}. In~\eqref{exact}, bound $\sum_y f_y^\ell$ between
$(\max_y f_y)^\ell$ and $|\X_K|^\ell$ for $\ell\ge1$, and between
$|\Deck_b(\X_K)|$ and $|\X_K|$ for $0<\ell<1$; Lemma~\ref{many}
and~\eqref{typeentropy} give $\cost_{\rm ex}(\ell)/n\to2\max\{1,\ell\}$,
while~\eqref{robust} and~\eqref{gauss} give $\cost_{\rm rob}(\ell)/n$.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=2.65cm,y=.76cm,font=\small]
 \draw[black!15] (0,2)--(2,2) (1,0)--(1,4);
 \draw[->] (0,0)--(2.25,0) node[right] {$\ell$};
 \draw[->] (0,0)--(0,4.52) node[above] {$\cost/n$};
 \foreach \a in {1,2} {\draw (\a,0)--(\a,-.09) node[below] {\a};}
 \foreach \a in {2,4} {\draw (0,\a)--(-.03,\a) node[left] {\a};}
 \draw[line width=1.5pt,ink] (0,2)--(1,2)--(2,4);
 \draw[line width=.95pt,densely dashed,rust] (0,.31731)--(2,3.68269)
  node[right,font=\scriptsize] {$t=-\tfrac12$};
 \draw[line width=.95pt,densely dashed,rust] (0,1.68269)--(2,2.31731)
  node[right,font=\scriptsize] {$t=\tfrac12$};
 \draw[line width=1.25pt,rust] (0,1)--(2,3)
  node[right,font=\scriptsize] {$t=0$};
 \fill (1,2) circle (1.65pt);
 \node[ink] at (.42,2.42) {exact};
 \node[rust] at (1.52,1.22) {robust};
 \begin{scope}[shift={(3.62,0)},x=1.68cm,y=1.52cm]
 \draw[black!15] (-1.5,1)--(1.5,1) (0,0)--(0,2) (-1.5,2)--(1.5,2);
 \draw[->] (-1.5,0)--(1.73,0) node[right] {$t$};
 \draw[->] (-1.5,0)--(-1.5,2.27) node[above] {$\HH(X\mid Y)/n$};
 \foreach \a in {-1,0,1} {\draw (\a,0)--(\a,-.04) node[below] {\a};}
 \foreach \a in {1,2} {\draw (-1.5,\a)--(-1.55,\a) node[left] {\a};}
 \draw[rust,line width=1.45pt] plot[smooth] coordinates {(-1.500,1.99730) (-1.450,1.99627) (-1.400,1.99489) (-1.350,1.99307) (-1.300,1.99068) (-1.250,1.98758) (-1.200,1.98360) (-1.150,1.97855) (-1.100,1.97219) (-1.050,1.96427) (-1.000,1.95450) (-0.950,1.94257) (-0.900,1.92814) (-0.850,1.91087) (-0.800,1.89040) (-0.750,1.86639) (-0.700,1.83849) (-0.650,1.80640) (-0.600,1.76986) (-0.550,1.72867) (-0.500,1.68269) (-0.450,1.63188) (-0.400,1.57629) (-0.350,1.51607) (-0.300,1.45149) (-0.250,1.38292) (-0.200,1.31084) (-0.150,1.23582) (-0.100,1.15852) (-0.050,1.07966) (0.000,1.00000) (0.050,0.92034) (0.100,0.84148) (0.150,0.76418) (0.200,0.68916) (0.250,0.61708) (0.300,0.54851) (0.350,0.48393) (0.400,0.42371) (0.450,0.36812) (0.500,0.31731) (0.550,0.27133) (0.600,0.23014) (0.650,0.19360) (0.700,0.16151) (0.750,0.13361) (0.800,0.10960) (0.850,0.08913) (0.900,0.07186) (0.950,0.05743) (1.000,0.04550) (1.050,0.03573) (1.100,0.02781) (1.150,0.02145) (1.200,0.01640) (1.250,0.01242) (1.300,0.00932) (1.350,0.00693) (1.400,0.00511) (1.450,0.00373) (1.500,0.00270)};
 \foreach \x/\y in {-.5/1.68269,0/1,.5/.31731}
    {\fill[rust] (\x,\y) circle (1.6pt);}
 \node at (.84,1.41) {$2\Phi(-2t)$};
 \end{scope}
\end{tikzpicture}
\caption{Left: the common limiting exact curve $2\max\{1,\ell\}$ and its
robust tangent lines at $t=-1/2,0,1/2$, touching at the corner $(1,2)$.
Right: the limiting robust slope $\HH(X\mid Y)/n\to2\Phi(-2t)$ across the
window $b=\tfrac12\log n+t\sqrt{\log n}$.}\label{fig:prices}
\end{figure}

\para{R\'enyi entropies and the series triad of transitions}
For $\ell>0$, $\ell\ne1$, the R\'enyi entropy
$\HH_\ell(Y)=(1-\ell)^{-1}\log\sum_y\Prob(Y=y)^\ell$ satisfies
$\cost_{\rm ex}(\ell)=\ell\log|\X_K|+(1-\ell)\HH_\ell(Y)$, so in the
critical window
\[
 \lim_{K\to\infty}\frac{\HH_\ell(Y)}{n}
 =\begin{cases}
 2 & 0<\ell<1,\\
 2\Phi(2t) & \ell=1,\\
 0 & \ell>1 ,
 \end{cases}
\]
retaining the $t$-dependence solely at the Shannon point $\ell=1$. This
complements the two logarithmic-scale arithmetic tensor transitions in
the companion papers: for the single-step distribution of $H_K$, exact
and robust costs separate below the Hausdorff/R\'enyi threshold
$\ell=1/p\approx0.7864$~\cite[Section~5]{L2}, while for merge-tie
recovery over ordered binary trees, Silver-rate stability breaks below
$\ell_{\rm c}\approx0.276702$~\cite{L3}. Here, for order recovery on
$\X_K$, the exact curve develops a corner at the tangency point $\ell=1$
itself, allowing the robust tangents to realize every slope in $(0,2)$.

\section{Further questions}\label{sec:open}
\para{One-dimensional versus two-dimensional typical behaviour}
Can a single smooth convex function on $\R$, fixed \emph{before} drawing
$h\sim U_b$, produce a diverging error ratio with probability tending to
one as in Proposition~\ref{typical}? If the one-dimensional function may
depend on $h\sim U_1$, adjacent high-rank step pairs appear with
probability tending to one by a second-moment calculation and yield a
one-dimensional worst-case blowup of order at least $(\ln M)^{p/2}$. For
a function fixed before the draw, however, monotonicity of $f'$ and
one-dimensional co-coercivity force $z_i-v_i-x_\star$ and $v_i$ to be
collinear of the same sign, giving a strictly negative expected
log-multiplier $\sum_{j\ge0}2^{-j-1}\ln|1-t\rho^{j-1}|-\tfrac12\ln(1+t^2)<0$
for every predictable slope ratio $t\in(0,\infty)$. Numerical optimization
over smooth convex splines up to $K=14$ suggests that the median ratio on
$\R$ remains bounded by $1+o(1)$, pointing to a genuine dimension
threshold between $\R$ and $\R^2$.

\para{The one-dimensional expected exponent}
Theorem~\ref{thm:moments} pins down the expected error exponent
$(\log\overline R_b^{(N)})/I_b\to\mathcal I^*(2p)/2\approx0.35058$ in
every dimension $N\ge2$. Does $(\log\overline R_b^{(1)})/I_b$ also
converge as $M\to\infty$, and is its limit strictly smaller than
$\mathcal I^*(2p)/2$?

\para{General rate-optimal schedules and random decks}
For an arbitrary rate-optimal family $\E(h)=O(n^{-p})$, the step-size and
split-tree rigidities of~\cite{L1,L2} constrain the multiset and balanced
cuts of $h$. Does $\log\max_{h'\in\Deck_b^{-1}(\Deck_b(h))}\E(h')/\E(h)$
remain comparable to $\log|\Deck_b^{-1}(\Deck_b(h))|$ across all
rate-optimal schedules? Conversely, for a uniform permutation
$X\sim\operatorname{Unif}(\X_K)$, how does $\E(X)$ concentrate across the
critical window $b=\tfrac12\log n+t\sqrt{\log n}$ when conditioned on a
typical deck $Y=\Deck_b(X)$?

\medskip
\noindent{\small\textit{Preparation.} OpenAI ChatGPT, OpenAI Codex, and
Google Antigravity were used in developing the arguments, drafting and
revising the manuscript, and checking numerical and combinatorial examples.}

\appendix
\section{The Silver block certificate}\label{app:cert}
We include the equal-scale case of the composition argument
in~\cite[Appendix~A]{L1}, in the notation of~\cite[Proposition~2.1]{L2}.
For each point $x$ set $v_x=\nabla f(x)$, $u_x=x-v_x$ and
$F_x=f(x)-\norm{v_x}^2/2$. Then
\[
 B(x,y)=F_x-F_y-\ip{v_y}{u_x-u_y}\ge0.
\]
Indeed $g=f-\ip{v_y}{\,\cdot\,}$ is minimized at $y$, and the smoothness
bound $g(x-\nabla g(x))\le g(x)-\norm{\nabla g(x)}^2/2$ gives the claim.
Taking $y=x_\star$ gives $F_x\ge f(x_\star)$, and adding $B(z,x_\star)\ge0$
to $B(x_\star,z)\ge0$ gives $\ip{z-v_z-x_\star}{v_z}\ge0$.

For a run from $s$ to $z$ of scale $A=1+\sum_i h_i$ write
\[
 C_A(s,z;w)=\norm{s-u_w}^2-\norm{u_z-u_w}^2
            -A^2\norm{v_z}^2-2A(F_z-F_w).
\]
We show that $C_A(s,z;w)\ge0$ for every $w$ when the run is a Silver
block. The empty run gives $C_1(s,s;w)=2B(w,s)$. Suppose the left copy
ends at $x$. The next step of size $1+\beta$, $\beta=A/\rho$, starts the
right copy at $u_x-\beta v_x$. Put $U=2A+\beta=\rho A$, so $\beta U=A^2$,
and abbreviate
\[
 C_L(w)=C_A(s,x;w),\qquad C_R(w)=C_A(u_x-\beta v_x,z;w).
\]
Grouping the squares gives the identity
\begin{align*}
 C_U(s,z;w)
 &=C_L(w)+C_R(w)+2\beta B(w,x)\\
 &\quad+\frac{A+\beta}{A-\beta}
   \bigl(C_R(x)+C_R(z)+2\beta B(z,x)\bigr).
\end{align*}
Indeed, the difference after subtracting the first line equals
$(A+\beta)[(A-\beta)\norm{v_x}^2-(U+A)\norm{v_z}^2+2(F_x-F_z)]$, and the
parenthesis on the second line is $A-\beta$ times that bracket by
$(A-\beta)^2=2\beta^2$ and $(A-\beta)(U+A)=2A^2$. All coefficients are
positive, proving the induction.

Taking $w=x_\star$ and dropping $2A(F_z-f(x_\star))\ge0$ gives the first
inequality in~\eqref{block}. For the second, complete the square,
\[
 \norm{s-x_\star}^2-(4A-2)(f(z)-f(x_\star))
 =C_A(s,z;x_\star)+2(A-1)B(x_\star,z)
   +\norm{z-x_\star-Av_z}^2 .
\]
Equality in the resulting bound is attained on the line. Start at one and
take $f(0)=0$, $f'(x)=\clip(x,-\eta,\eta)$ with $\eta=1/(2A-1)$. The
steps sum to $A-1$, so the run stays at or above
$1-\eta(A-1)=A\eta\ge\eta$. Direct substitution gives $2f(A\eta)=\eta$,
proving~\eqref{silverrate}. This flat ramp gives the same error for every
permutation of the block.

\section{An arithmetic lower bound for a block}\label{app:arith}
We adapt the rank argument of~\cite{ATG} and the colouring reduction
of~\cite{L3} to obtain both cut bounds simultaneously on one summand
of~\eqref{target}.

\begin{lemma}\label{equal}
Suppose a block of~\eqref{target} has $N$ observations and $F$ inputs per
observation, with $N,F$ allowed to depend on $m$. For any lossless $g$, a
representation as in~\eqref{arith} with squared error $o(NF)$ on this
block satisfies
\[
 C_m\ge\log N+\ell\log F-o(m).
\]
\end{lemma}
\begin{proof}
Project the input and observation sites onto the block. Colour all
correction labels independently and uniformly in $[F]$. Each observation
uses $F$ distinct labels, hence sees
$F(1-(1-1/F)^F)\ge F/2$ distinct colours in expectation. Fix a colouring
$\gamma$ producing $P\ge NF/2$ distinct observation--colour pairs.

At the correction site $e$, map $e_u^{(e)}$ to $\sigma_u e_{\gamma(u)}^{(e)}$
for independent uniform signs $\sigma_u\in\{\pm1\}$. Off-diagonal cross
terms vanish in expectation, so some sign choice does not increase the
squared error; cancel $\sigma_{g(x)}$ locally at the input site $a$,
which knows $g(x)$. All maps are integral.

Flatten the input site $a$ against the outer pair $(o,e)$. Selecting one
input $x$ per observation--colour pair and the matching columns extracts
an identity minor of order $P$ without requiring any joint map between
$o$ and $e$:
\[
 I_P=Z+2^z B+E,\qquad 2^s Z,B\ \text{integral},\qquad
 \norm E_F^2=o(P),
\]
where $s=s_m$, $z=z_m$ and $Z$ comes from the transformed $U_m$. Put
$k=\operatorname{rank}(I_P-E)$ and $r=\operatorname{rank} Z$. Because $E$
acts as the identity on $\ker(I_P-E)$, we have
$k\ge P-\norm E_F^2=P-o(P)$. If $r<k$, expand a nonzero $k$-minor of
$Z+2^z B$ by columns; every nonzero term uses at most $r$ columns of $Z$,
so the determinant is a nonzero integer multiple of $2^{z(k-r)-sr}$.
Hadamard's inequality and the arithmetic--geometric mean inequality give
\[
 2^{z(k-r)-sr}
 \le \left(\frac{\norm{I_P-E}_F}{\sqrt k}\right)^k=2^{o(P)} .
\]
Since $s/z\to0$ and $z\ge1$, this forces $r\ge P-o(P)$.

Because $U_m$ has $2^{o(m)}$ summands, rank subadditivity gives one
transformed summand of input rank at least $NF\,2^{-o(m)}$. Its outer
flattenings have ranks $r_o\le N$ at $o$ and $r_e\le F$ at $e$ with
$r_o r_e\ge NF\,2^{-o(m)}$, whence $r_o\ge N2^{-o(m)}$ and
$r_e\ge F2^{-o(m)}$ on the \emph{same} summand. Across any point
$t\in(-1,0)$, fixing all crossing wire indices separates $o$ from
$\{a,e\}$, so the crossing wire dimensions have product at least $r_o$;
likewise every cut $t\in(0,\ell)$ separating $\{o,a\}$ from $e$ has
wire-dimension product at least $r_e$. Integrating the binary logarithm
of this product over $(-1,0)\cup(0,\ell)$ counts each wire at its length
and gives $C_m\ge\log r_o+\ell\log r_e$.
\end{proof}

\begin{remark}
If an intermediate site $c\in(0,\ell)$ must also receive $g(x)$ as
in~\cite{L3}, first contract site $c$ against independent uniform signs
and cancel them locally at $a$ before applying Lemma~\ref{equal}; the
same lower bound $\log N+\ell\log F-o(m)$ follows.
\end{remark}

\phantomsection\addcontentsline{toc}{section}{References}
\markboth{References}{}
\makeatletter\let\@mkboth\@gobbletwo\makeatother
\end{document}